\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,
  pdftitle={A Reference-Tail Threshold for Global Hadamard Regularity from Standard Quantum f-Divergences},
  pdfauthor={Lin Tao},
  pdfsubject={Hadamard regularity and quantum divergences},
  pdfkeywords={Hadamard states, standard quantum f-divergence, operator convexity, bosonic Fock space, geometric occupation states}}
\setlist{nosep}
\allowdisplaybreaks

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Dom}{Dom}

\newcommand{\Fock}{\mathcal F}
\newcommand{\HH}{\mathcal H}
\newcommand{\NN}{\mathbb N}
\newcommand{\RR}{\mathbb R}
\newcommand{\TT}{\mathbb T}
\newcommand{\CC}{\mathbb C}
\newcommand{\cS}{\mathcal S}

\newcommand{\one}{\mathbf 1}
\newcommand{\HS}{\mathcal S_2}
\newcommand{\logp}{\log_+}
\newcommand{\Dstd}{S^{\rm std}}

\title{A Reference-Tail Threshold for Global Hadamard Regularity from Standard Quantum \texorpdfstring{$f$}{f}-Divergences}
\author{Lin Tao\\
\small Independent Researcher, Shanghai, China\\
\small \href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com}\\
\small ORCID: \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
For a massive scalar field on an ultrastatic torus, which reference states make finiteness of all logarithmic orders of standard quantum $f$-divergence imply global two-point Hadamard regularity? We fix a faithful product of geometric mode distributions with rapidly decreasing mean occupations and parameters $q_k=\exp(-b_k)$. For the explicit operator-convex family $g_p$ defined below, the implication holds for every normal target if and only if $b_k$ eventually dominates a positive power of the mode frequency. The criterion concerns the guarantee over all targets. One regular target cannot certify the bound. Each integer order $p\geq2$ need only be finite separately. Binary measurements of occupation tails give rapid decay of the target occupations. A fourth-root estimate controls anomalous correlations, and Hilbert--Schmidt convergence identifies the resulting distribution with the field two-point function. When the power bound fails, a single faithful finite-energy mixture supported in part on sparse one-particle modes has finite divergences at every order but fails the Hadamard condition.
\end{abstract}


\section{Introduction}

The Hadamard condition is the microlocal regularity requirement used to control the short-distance singularity of the two-point function of a free field on curved spacetime. On an ultrastatic spacetime with compact spatial section, it is natural to express this regularity in terms of high-frequency mode data. A separate question is whether a quantitative comparison of an arbitrary normal state with a fixed reference state can force this regularity.

This paper addresses that question for one explicit family of standard quantum $f$-divergences. The reference state is not the vacuum: it is a faithful, normal, mode-factorized geometric state with mean occupation
\[
 \bar n_k=\frac{1}{e^{b_k}-1}.
\]
The parameter $b_k$ is a mode-dependent reference cost. We show that the eventual positive-power lower bound on this cost is exactly the threshold for the following universal implication over normal target states: finiteness of every fixed integer-order logarithmic divergence forces a globally Hadamard two-point function.

The quantifiers are important. For a fixed reference $\sigma$, the assertion is
\[
 \forall\rho\in\cS_{\rm n}(\mathcal B(\Fock)),\quad
 \left[\forall p\in\NN,\ p\geq2:\quad
 \Dstd_{g_p}(\rho\Vert\sigma)<\infty\right]
 \Longrightarrow W_\rho-W_0\in C^\infty(M\times M).
 \tag{1.1}
\]
There is no uniformity in $p$: the value of the divergence and the constants in the estimates may depend on $p$. Nor is the conclusion a necessity statement for individual Hadamard states. The theorem classifies those fixed references for which the implication (1.1) holds for every normal target.

Two directions are needed. If $b_k$ has no eventual positive-power lower bound, we construct one fixed faithful normal target, independent of $p$, whose divergences are finite at every fixed integer order but whose two-point function is not Hadamard. Conversely, if $b_k$ has a positive-power lower bound, we prove that every normal target satisfying all the divergence conditions has rapidly decreasing mode occupations, finite expected energy, and a smooth two-point difference from the vacuum. The second direction does not assume that the target is diagonal, quasifree, gauge invariant, centered, or of finite energy.

\subsection{Relation to prior work and attribution}

The standard $f$-divergence, its support terms, and its data-processing inequality under normal unital Schwarz maps are established in Hiai's operator-algebraic treatment \cite{Hiai2018}. We use that framework, not a measured or maximal divergence. In particular, the binary reduction below is a data-processing lower bound on the actual divergence; it is not an identity between the global divergence and a two-outcome measurement.

A related exterior problem concerns Hadamard extension under local information bounds \cite{Local}. A second study treats quantitative stability relative to a thermal state on a local algebra \cite{Stability}. Section~6 identifies the common thermal case and explains the different quantifiers.

Fewster and Verch prove a close spectral-regularity result for pure quasifree Fock representations on ultrastatic slab spacetimes with compact Cauchy surface: under a polynomial bound on the Bogoliubov coefficients, finiteness of fluctuations of Wick squares of all time derivatives is equivalent to rapid decay of the Bogoliubov data \cite[Theorem 2.2]{FewsterVerch2013}. This is an important antecedent for all-orders regularity criteria. Their criterion is formulated in terms of Wick-square fluctuations and a pure quasifree Bogoliubov parametrization, not standard relative $f$-divergences against a fixed faithful mixed geometric reference, and it does not give the threshold in the theorem below.

We use the smooth-difference characterization of Hadamard two-point functions \cite{Radzikowski1996}. The question is which fixed references enforce this condition for all normal targets.

\section{Model, reference state, and divergence family}

Let
\[
 M=\RR\times\TT^d,\qquad d\geq1,\qquad m>0,
\]
with the standard ultrastatic metric and torus volume $V$. Set
\[
 \omega_k=(|k|^2+m^2)^{1/2},\qquad k\in\mathbb Z^d,
\]
and let
\[
 \HH=\ell^2(\mathbb Z^d),\qquad
 \Fock=\Gamma_s(\HH)
\]
be the one-particle and bosonic Fock spaces in the standard vacuum representation. We use all positive-frequency modes
\[
 u_k(t,x)=\frac{1}{\sqrt{2V\omega_k}}
 e^{-i\omega_k t+ik\cdot x},\qquad k\in\mathbb Z^d,
 \tag{2.1}
\]
with the real field expansion
\[
 \Phi(t,x)=\sum_{k\in\mathbb Z^d}
 \left(a_k u_k(t,x)+a_k^*\overline{u_k(t,x)}\right).
 \tag{2.2}
\]
The modes $k$ and $-k$ are distinct positive-frequency annihilation modes. Complex conjugation of $u_k$ is a negative-frequency solution, not a second positive-frequency annihilation mode.

Fix $b_k>0$ and put
\[
 q_k=e^{-b_k},\qquad
 \bar n_k=\frac{q_k}{1-q_k}=\frac{1}{e^{b_k}-1}.
 \tag{2.3}
\]
The reference hypothesis is
\[
 \bar n_k=O(\langle k\rangle^{-N})
 \quad\text{for every }N>0.
 \tag{R1}
\]
In particular, $\sum_kq_k<\infty$, so
\[
 Z:=\prod_{k\in\mathbb Z^d}(1-q_k)>0.
\]
For a finite-support occupation configuration $n=(n_k)$ define
\[
 Q(n)=Z\exp\left(-\sum_kb_kn_k\right).
 \tag{2.4}
\]
The finite-support occupation configurations form a countable orthonormal basis of $\Fock$. The product formula and $\sum_kq_k<\infty$ show that the $Q(n)$ sum to one. Thus
\[
 \sigma=\sum_nQ(n)|n\rangle\langle n|
 \tag{2.5}
\]
is an actual normal density operator on $\mathcal B(\Fock)$, and every basis eigenvalue is strictly positive. Hence $\sigma$ is faithful.

Its two-point difference from the ultrastatic vacuum is
\[
 W_\sigma-W_0=
 \sum_k\bar n_k\left(u_k\otimes\bar u_k+\bar u_k\otimes u_k\right).
 \tag{2.6}
\]
Condition (R1) implies absolute local uniform convergence of this series with every spacetime derivative. Consequently $W_\sigma-W_0\in C^\infty(M\times M)$ and $\sigma$ is Hadamard.

For every integer $p\geq2$ define
\[
 g_p(t)=\int_e^\infty
 \frac{(t-1)^2}{t+s}\frac{(\log s)^{p-1}}{s}\,ds,
 \qquad t>0.
 \tag{2.7}
\]
We use the standard divergence in the target/reference order
\[
 D_p(\rho\Vert\sigma):=
 \Dstd_{g_p}(\rho\Vert\sigma).
 \tag{2.8}
\]
For clarity, Hiai's standard divergence includes both support contributions:
\[
 \Dstd_f(\rho\Vert\sigma)
 =\int_{(0,\infty)} f(t)\,d\mu_{\rho,\sigma}(t)
 +f(0^+)\,\sigma(1-s(\rho))
 +f'(+\infty)\,\rho(1-s(\sigma)),
 \tag{2.9}
\]
where $\mu_{\rho,\sigma}$ is the spectral measure of $\Delta_{\rho,\sigma}$ in $\xi_\sigma$. The integral excludes zero, whose contribution is written separately. Here $s(\rho)$ and $s(\sigma)$ are support projections and
$f'(+\infty)=\lim_{t\to\infty}f(t)/t$ is the recession slope. Endpoint conventions are retained throughout. Since $\sigma$ is faithful, the last support term is zero for every target; the first term is finite-valued at zero for the present $g_p$.

\begin{lemma}[Kernel properties]
For each integer $p\geq2$, $g_p$ is nonnegative and operator convex on $(0,\infty)$, with
\[
 g_p(1)=g_p'(1)=0,\qquad
 g_p(0^+)=\int_e^\infty\frac{(\log s)^{p-1}}{s^2}\,ds<\infty,
 \qquad g_p'(+\infty)=+\infty.
 \tag{2.10}
\]
Moreover, there are constants $C_p,c_p>0$ such that
\[
 0\leq g_p(t)\leq C_p\left[1+t\left(1+\logp^pt\right)\right]
 \quad(t>0),
 \tag{2.11}
\]
and, for $t\geq e^2$,
\[
 g_p(t)\geq c_p t(\log t)^p,
 \qquad c_p=\frac{1-2^{-p}}{8p}.
 \tag{2.12}
\]
\end{lemma}

\begin{proof}
For each $s\geq e$,
\[
 \frac{(t-1)^2}{t+s}
 =t-(s+2)+\frac{(s+1)^2}{t+s}.
 \tag{2.13}
\]
The right side is operator convex because the first two terms are affine and $A\mapsto(A+sI)^{-1}$ is operator convex on positive operators. Integrating positive multiples over finite intervals and passing to the locally uniform pointwise limit proves operator convexity of $g_p$. The remaining normalization and endpoint statements follow directly from (2.7). For the lower bound, when $e\leq s\leq t$ and $t\geq e^2$,
\[
 \frac{(t-1)^2}{t+s}\geq\frac{t}{8}.
\]
Therefore
\[
 g_p(t)\geq\frac{t}{8}\int_e^t\frac{(\log s)^{p-1}}{s}\,ds
 =\frac{t}{8p}\big((\log t)^p-1\big)
 \geq\frac{1-2^{-p}}{8p}t(\log t)^p.
\]
For the upper bound, split the integral at $s=t$ when $t\geq e$. On $e\leq s\leq t$, use $(t-1)^2/(t+s)\leq t$; on $s\geq t$, use $(t-1)^2/(t+s)\leq t^2/s$. The two contributions are bounded by
\[
 \frac{t}{p}(\log t)^p
 +t\int_1^\infty(\log t+\log y)^{p-1}y^{-2}\,dy,
\]
which is at most $C_pt(1+\log^p t)$. On bounded $t$-intervals the integral is continuous and bounded, giving (2.11). Finally (2.12) implies $g_p(t)/t\to\infty$.
\end{proof}

\section{Main theorem}

\begin{theorem}[Sharp reference-tail criterion]\label{thm:main}
Assume (R1), and fix the faithful geometric reference state $\sigma$ in (2.5). The following are equivalent:
\begin{enumerate}[label=(\roman*)]
\item For every normal state $\rho$ on $\mathcal B(\Fock)$, if
\[
 D_p(\rho\Vert\sigma)<\infty
 \quad\text{for every integer }p\geq2,
 \tag{3.1}
\]
then the two-point function of $\rho$ exists as a distribution and
\[
 W_\rho-W_0\in C^\infty(M\times M).
 \tag{3.2}
\]
\item There are constants $a,c>0$ and $K<\infty$ such that
\[
 b_k\geq c\,\omega_k^a
 \qquad\text{whenever }\omega_k\geq K.
 \tag{3.3}
\]
\end{enumerate}
The quantifier in (i) is pointwise in $p$: no uniform bound on $D_p$ as $p\to\infty$ is assumed. No diagonality, quasifreeness, gauge invariance, centering, finite energy, or prior field-moment assumption is imposed on $\rho$.
\end{theorem}

\begin{proof}
We prove (ii)$\Rightarrow$(i) in \cref{sec:sufficiency} and (i)$\Rightarrow$(ii) by contraposition in \cref{sec:counterexample}.
\end{proof}

\section{Failure of the power bound: a faithful sparse counterexample}\label{sec:counterexample}

Assume that (3.3) fails. Then for every integer $j\geq1$ and every frequency cutoff $R$ there is a mode $k$ with
\[
 \omega_k\geq R,\qquad b_k<\omega_k^{1/j}.
\]
Otherwise one fixed exponent $1/j$ would give an eventual positive-power lower bound. Recursively choose distinct modes $k_j$, avoiding all previously selected $\pm k_i$, so that
\[
 \omega_j:=\omega_{k_j}\geq2^{j^2},
 \qquad b_j:=b_{k_j}\leq\omega_j^{1/j}.
 \tag{4.1}
\]
The avoidance is possible because the violating modes are unbounded in frequency.

Choose $\eta>0$ so small that
\[
 w_j=\eta\omega_j^{-2},\qquad
 W:=\sum_{j\geq1}w_j<1.
 \tag{4.2}
\]
Define the diagonal state
\[
 \tau=(1-W)|\Omega\rangle\langle\Omega|
 +\sum_{j\geq1}w_j|1_{k_j}\rangle\langle1_{k_j}|.
 \tag{4.3}
\]
It is a normal density operator with
\[
 \Tr(\tau N)=\sum_jw_j<\infty,
 \qquad
 \Tr(\tau H_0)=\sum_jw_j\omega_j
 =\eta\sum_j\omega_j^{-1}<\infty,
 \tag{4.4}
\]
where $N=d\Gamma(1)$ and $H_0=d\Gamma(\omega)$. Thus the sparse state has finite expected particle number and finite expected free-field energy.

The unregularized $\tau$ is not the target used in the theorem. To remove its zero-support contribution to a standard divergence, fix $0<\theta<1$ once and set
\[
 \rho_\theta=(1-\theta)\tau+\theta\sigma.
 \tag{4.5}
\]
Since $\rho_\theta\geq\theta\sigma$ and $\sigma$ is faithful, $\rho_\theta$ is faithful. Both support terms in (2.9) therefore vanish. The target is normal and has finite energy.

Let $P(n)$ be the occupation-basis probability of $\tau$ and $Q(n)$ that of $\sigma$. Then
\[
 R_\theta(n)=\theta Q(n)+(1-\theta)P(n),
 \qquad
 t_n:=\frac{R_\theta(n)}{Q(n)}
 =\theta+(1-\theta)x_n,
 \quad x_n:=\frac{P(n)}{Q(n)}.
 \tag{4.6}
\]
The actual standard divergence is exactly the commuting-basis sum
\[
 D_p(\rho_\theta\Vert\sigma)
 =\sum_nQ(n)g_p(t_n).
 \tag{4.7}
\]
This is an exact evaluation of the global standard divergence, not a binary data-processing estimate. Since $t_n\geq\theta$, $t_n\leq1+x_n$, and $\logp t_n\leq\logp x_n$, the upper bound (2.11) yields
\[
 Q(n)g_p(t_n)
 \leq C_{p,\theta}
 \left[Q(n)+(Q(n)+P(n))(1+\logp^p x_n)\right].
 \tag{4.8}
\]
Outside the support of $P$, the logarithmic term vanishes. On the vacuum and selected one-particle configurations,
\[
 \logp x_0=O(1),\qquad
 \logp x_j
 =\logp\left(\frac{w_je^{b_j}}{Z}\right)
 \leq b_j+|\log Z|.
 \tag{4.9}
\]
It is therefore enough to check
\[
 \sum_jw_j(1+b_j^p)<\infty,
 \qquad
 \sum_ke^{-b_k}(1+b_k^p)<\infty.
 \tag{4.10}
\]
The second sum follows from (R1): $e^{-b_k}\leq\bar n_k$ and
$b_k^pe^{-b_k}\leq C_pe^{-b_k/2}\leq C_p\sqrt{\bar n_k}$, which is rapidly decreasing. For the first sum, if $j\geq2p$, then (4.1) gives
\[
 w_jb_j^p
 \leq\eta\omega_j^{-2+p/j}
 \leq\eta\omega_j^{-3/2}
 \leq\eta 2^{-3j^2/2}.
 \tag{4.11}
\]
The finite initial segment is harmless. Thus the same target $\rho_\theta$, chosen independently of $p$, satisfies
\[
 D_p(\rho_\theta\Vert\sigma)<\infty
 \quad\text{for every fixed integer }p\geq2.
 \tag{4.12}
\]

It remains to prove that $\rho_\theta$ is not Hadamard. At equal time,
\[
 (W_\tau-W_0)(0,x;0,y)
 =\sum_j\frac{w_j}{2V\omega_j}
 \left(e^{ik_j\cdot(x-y)}+e^{-ik_j\cdot(x-y)}\right).
 \tag{4.13}
\]
This series is absolutely and uniformly convergent because
$\sum_jw_j/\omega_j<\infty$. In particular, the equal-time restriction is an actual continuous function; no unlicensed pullback of a general distribution is used. At Fourier frequency $+k_j$, the reference coefficient in $W_\sigma-W_0$ is
\[
 \frac{\bar n_{k_j}+\bar n_{-k_j}}{2V\omega_j}.
\]
By (R1), this is at most $w_j/(4V\omega_j)$ for all sufficiently large $j$. The avoidance of previously selected $\pm$ modes ensures that no other sparse target mode contributes at the same Fourier frequency. Consequently the coefficient of $W_{\rho_\theta}-W_\sigma=(1-\theta)(W_\tau-W_\sigma)$ at $+k_j$ has magnitude at least
\[
 \frac{(1-\theta)w_j}{4V\omega_j}
 =\frac{(1-\theta)\eta}{4V\omega_j^3}.
 \tag{4.14}
\]
These coefficients are not rapidly decreasing. A smooth function on the equal-time torus has rapidly decreasing Fourier coefficients, so the equal-time restriction of $W_{\rho_\theta}-W_\sigma$ is not smooth. Since $W_\sigma-W_0$ is smooth, $W_{\rho_\theta}-W_0$ cannot be smooth. Thus $\rho_\theta$ is not Hadamard, while (4.12) holds. This contradicts (i), proving the contrapositive.

\section{Positive-power reference cost: arbitrary normal targets are Hadamard}\label{sec:sufficiency}

Assume (3.3), and let $\rho$ be any normal state satisfying (3.1). Let $T$ be its density operator. For each mode $k$ let $N_k=a_k^*a_k$, and for $j\geq1$ define the bounded spectral projection
\[
 P_{k,j}=\one_{[j,\infty)}(N_k).
 \tag{5.1}
\]
The reference is geometric in each mode, hence
\[
 q_{k,j}:=\sigma(P_{k,j})=e^{-jb_k}.
 \tag{5.2}
\]
In particular, $0<q_{k,j}<1$.

\subsection{Binary data processing and a uniform event estimate}

The two-dimensional abelian algebra
\[
 \mathcal A_{k,j}=\operatorname{span}\{P_{k,j},1-P_{k,j}\}
 \cong\CC^2
\]
is included into $\mathcal B(\Fock)$ by a normal unital $*$-homomorphism. Since $g_p$ is operator convex, Hiai's data-processing theorem applies to this inclusion \cite[Theorem 4.1(iv)]{Hiai2018}. Write
\[
 x_{k,j}=\rho(P_{k,j}),\qquad q=q_{k,j}.
\]
The restricted standard divergence is exactly the binary classical expression
\[
 \begin{aligned}
 \Dstd_{g_p}(\rho|_{\mathcal A_{k,j}}\Vert
 \sigma|_{\mathcal A_{k,j}})
 ={}&qg_p(x_{k,j}/q)\\
 &+(1-q)g_p((1-x_{k,j})/(1-q)).
 \end{aligned}
 \tag{5.3}
\]
The endpoint $g_p(0^+)$ is finite, and the reference is faithful on this two-atom algebra. Both binary atoms are retained. Because $g_p\geq0$, data processing gives
\[
 D_p(\rho\Vert\sigma)
 \geq qg_p(x_{k,j}/q).
 \tag{5.4}
\]
This is a lower bound on the actual global divergence by a restricted divergence; the two quantities are not identified.

\begin{lemma}[Uniform occupation-event bound]\label{lem:event}
For every fixed integer $p\geq2$ and all $k\in\mathbb Z^d$, $j\geq1$,
\[
 \rho(P_{k,j})\leq e^2e^{-jb_k/2}
 +\frac{2^p}{c_p}\frac{D_p(\rho\Vert\sigma)}{(jb_k)^p}.
 \tag{5.5}
\]
The constants are independent of both $j$ and $k$.
\end{lemma}

\begin{proof}
Put $b=b_k$, $q=e^{-jb}$, and $x=\rho(P_{k,j})$. If $jb<4$, then $e^2e^{-jb/2}>1$ and the estimate is trivial. Suppose $jb\geq4$. If $x\leq e^{-jb/2}$, the first term suffices. Otherwise $x/q>e^{jb/2}\geq e^2$, and (2.12), (5.4) imply
\[
 D_p(\rho\Vert\sigma)
 \geq c_p x\left(\log\frac{x}{q}\right)^p
 \geq c_p x\left(\frac{jb}{2}\right)^p.
\]
Rearranging gives the second term in (5.5).
\end{proof}

\subsection{Rapid decay of the mode occupations}

Define the possibly extended expectation
\[
 r_k:=\rho(N_k).
\]
By the spectral tail identity and monotone convergence,
\[
 r_k=\sum_{j\geq1}\rho(P_{k,j}).
 \tag{5.6}
\]
Summing (5.5) yields
\[
 r_k\leq\frac{e^2}{e^{b_k/2}-1}
 +\frac{2^p\zeta(p)}{c_p}
 D_p(\rho\Vert\sigma)b_k^{-p}.
 \tag{5.7}
\]
This first proves $r_k<\infty$ for every fixed mode, without assuming it. From (3.3), for sufficiently high frequencies,
\[
 r_k\leq C e^{-c\omega_k^a/2}
 +C_pD_p(\rho\Vert\sigma)\omega_k^{-ap}.
 \tag{5.8}
\]
Given any $L>0$, choose an integer $p\geq2$ with $ap>L$. Since (3.1) holds for this fixed $p$,
\[
 r_k=O(\omega_k^{-L})\quad\text{for every }L>0.
 \tag{5.9}
\]
No limit in $p$ and no uniformity of $D_p$ is used. Since $d<\infty$, lattice counting gives
\[
 \sum_kr_k<\infty,\qquad R:=\sup_kr_k<\infty,
 \qquad \sum_k\omega_k^A r_k^{1/4}<\infty
 \quad\text{for every }A\geq0.
 \tag{5.10}
\]
In particular, the expected total number and energy are finite:
\[
 \Tr(TN)=\sum_kr_k<\infty,
 \qquad \rho(H_0)=\sum_k\omega_kr_k<\infty.
 \tag{5.11}
\]
These are consequences of the divergence assumptions, not hypotheses on the target.

\subsection{Normal and anomalous correlations}

Define
\[
 \gamma_{kl}=\rho(a_k^*a_l),\qquad
 \alpha_{kl}=\rho(a_ka_l).
 \tag{5.12}
\]
The expressions are justified by the number-form domain established below. Positivity and the state Cauchy--Schwarz inequality give
\[
 |\gamma_{kl}|^2\leq r_kr_l.
 \tag{5.13}
\]
For the anomalous correlations, use Cauchy--Schwarz in both orders and the canonical commutation relations:
\[
 |\alpha_{kl}|^2\leq(1+r_k)r_l,
 \qquad
 |\alpha_{kl}|^2\leq(1+r_l)r_k.
 \tag{5.14}
\]
Multiplying these inequalities and using $R<\infty$ gives the fourth-root estimate
\[
 \boxed{
 |\alpha_{kl}|
 \leq[(1+r_k)(1+r_l)r_kr_l]^{1/4}
 \leq(1+R)^{1/2}(r_kr_l)^{1/4}.
 }
 \tag{5.15}
\]
The square-root product sometimes obtained by replacing the last fourth root is false; the two-mode vector
\[
 \frac{\sqrt3}{2}|00\rangle+\frac12|11\rangle
\]
has $r_1=r_2=1/4$ but $|\langle a_1a_2\rangle|=\sqrt3/4>\sqrt5/8=(1+R)^{1/2}(r_1r_2)^{1/2}$. The fourth-root bound is sufficient: by (5.9), for every $A,B\geq0$,
\[
 \sum_{k,l}\omega_k^A\omega_l^B
 \left(|\gamma_{kl}|+|\alpha_{kl}|\right)<\infty.
 \tag{5.16}
\]
Indeed, the normal part factors into sums of $\omega_k^A r_k^{1/2}$ and the anomalous part into sums of $\omega_k^A r_k^{1/4}$, all finite by rapid decay. First moments are included in these uncentered second moments; no centering assumption is needed.

\subsection{The actual two-point distribution and the Hilbert--Schmidt domain}

Let $N=d\Gamma(1)$ be the total number operator, defined as the monotone limit of finite-mode number sums. From (5.11),
\[
 \|N^{1/2}T^{1/2}\|_2^2=\Tr(TN)<\infty.
 \tag{5.17}
\]
For every $h\in\HH$, the standard Fock estimates on $\Dom(N^{1/2})$ are
\[
 \begin{aligned}
 \|a(h)\Psi\|^2&\leq\|h\|^2\|N^{1/2}\Psi\|^2,\\
 \|a^*(h)\Psi\|^2&\leq\|h\|^2
 \left(\|N^{1/2}\Psi\|^2+\|\Psi\|^2\right).
 \end{aligned}
 \tag{5.18}
\]
Applying these estimates to the columns of $T^{1/2}$ gives
\[
 \begin{aligned}
 \|a(h)T^{1/2}\|_2^2&\leq\|h\|^2\Tr(TN),\\
 \|a^*(h)T^{1/2}\|_2^2&\leq\|h\|^2(\Tr(TN)+1).
 \end{aligned}
 \tag{5.19}
\]
For a real test function $f\in C_0^\infty(M)$, let $\kappa f\in\HH$ be its vacuum one-particle vector and write
\[
 \Phi(f)=a(\kappa f)+a^*(\kappa f)
\]
on the usual Fock form domain. Equation (5.19) shows that $\Phi(f)T^{1/2}$ is Hilbert--Schmidt, continuously in the one-particle test-function seminorms. Define the ordered two-point form by
\[
 W_\rho(f,g):=
 \langle\Phi(f)T^{1/2},\Phi(g)T^{1/2}\rangle_2,
 \tag{5.20}
\]
where $\langle A,B\rangle_2=\Tr(A^*B)$ is antilinear in the first entry.

The identification with the original Weyl-state two-point function can be made without assigning an unverified operator product to two unbounded fields. For real $f$, let $W(tf)=e^{it\Phi(f)}$. The spectral theorem and the finite second moment give
\[
 \frac{(W(tf)-1)T^{1/2}}{t}
 \longrightarrow i\Phi(f)T^{1/2}
 \quad\text{in }\HS,
 \qquad t\to0.
 \tag{5.21}
\]
Indeed, the scalar difference quotient is pointwise convergent and bounded in modulus by $|\lambda|$, which is square-integrable against the state spectral measure of $\Phi(f)$. Applying (5.21) in both variables yields
\[
 \begin{aligned}
 W_\rho(f,g)
 =\lim_{t,s\to0}\frac{1}{ts}
 \Tr\!\left[T(W(tf)-1)^*(W(sg)-1)\right].
 \end{aligned}
 \tag{5.22}
\]
This is the ordered two-variable Weyl difference pairing. It equals the Hilbert--Schmidt pairing (5.20); complexification gives the bilinear two-point distribution with the chosen field convention. Finite-mode truncations converge to the same pairing in Hilbert--Schmidt norm. Thus the mode coefficients in (5.12) represent the actual two-point distribution of the original normal state, not a formal Fourier ansatz.

\subsection{Smoothness of the two-point difference}

For multi-indices $\mu$,
\[
 |\partial^\mu u_k(t,x)|
 \leq C_\mu\omega_k^{|\mu|-1/2}
 \tag{5.23}
\]
uniformly on $M$. The finite-mode expansion and its Hilbert--Schmidt limit give
\[
\begin{aligned}
 W_\rho(x,y)-W_0(x,y)=\sum_{k,l}\big[&
 \gamma_{lk}u_k(x)\overline{u_l(y)}
 +\gamma_{kl}\overline{u_k(x)}u_l(y)\\
 &+\alpha_{kl}u_k(x)u_l(y)
 +\overline{\alpha_{kl}}\overline{u_k(x)}\overline{u_l(y)}\big].
\end{aligned}
\tag{5.24}
\]
By (5.16) and (5.23), every derivative series is absolutely and uniformly convergent on $M\times M$. For the anomalous terms, the bound uses (5.15), hence fourth roots, not the false square-root product. It follows that
\[
 W_\rho-W_0\in C^\infty(M\times M).
 \tag{5.25}
\]
The vacuum is Hadamard on the ultrastatic spacetime; the target is a normal Fock state, so positivity, the field equation and the canonical commutation relations are inherited from the Fock representation. The smooth-difference characterization therefore implies that $\rho$ is Hadamard. This completes the proof of (i) from (ii).

\section{Which references give a universal guarantee?}

\paragraph{One target cannot determine the threshold.}
Take $b_k=\log^2(2+\omega_k)$. Then (R1) holds since $b_k/\log\omega_k\to\infty$, yet $b_k/\omega_k^a\to0$ for every $a>0$. For this very same reference, $\rho=\sigma$ has $D_p=0$ at every order and a smooth vacuum difference by (2.6), while the faithful finite-energy state of Section~4 satisfies (3.1) and violates (3.2). The necessity of (3.3) thus concerns the guarantee for \emph{every} normal target at fixed $\sigma$.

\paragraph{Changing the reference in an extension problem.}
In Minkowski space, \cite[Theorem~9.1(3) and Sec.~13]{Local} constructs at each mass one finite-energy quasifree pair with a globally Hadamard reference. For each real order $p>1$ the divergences there are bounded over the specified exterior double cones, yet the target restriction admits no Hadamard extension. The reference populates selected packets and leaves their orthogonal complement in the vacuum. That example shows how a change of reference can defeat extension. Here every mode has positive geometric ratio, the algebra is $\mathcal B(\Fock)$ on the massive torus, and Theorem~\ref{thm:main} classifies all references in (R1). We make no extension claim.

\paragraph{Overlap at thermal equilibrium.}
For $b_k=\beta\omega_k$, $\beta>0$, (3.3) holds with $a=1$. The thermal study \cite[Sec.~9]{Stability} uses the same kernels (2.7) on the local algebra of $Q$. For a global target satisfying (3.1), data processing gives finiteness at every order after restriction. Moreover,
\[
 (W_\rho-W_\sigma)|_{Q\times Q}
 = (W_\rho-W_0)|_{Q\times Q}-(W_\sigma-W_0)|_{Q\times Q}
\]
is already smooth by (3.2) and (2.6). This is the shared qualitative conclusion. The local theorem starts with local bounds alone, which give no reverse data-processing estimate for global occupation events. The finite-order continuity estimates for relative stress and four fixed smearings in \cite{Stability} are separate quantitative results. Our criterion concerns only global two-point regularity.

\section{Conclusion}

For the fixed family of faithful geometric references satisfying (R1), the eventual positive-power lower bound on $b_k$ is exactly the condition under which finiteness of every fixed integer-order standard divergence $\Dstd_{g_p}(\rho\Vert\sigma)$ forces every normal target state to have a global Hadamard two-point function. The counterexample direction uses one faithful finite-energy target independent of $p$; the sufficient direction covers arbitrary normal targets and derives finite energy and the actual two-point distribution rather than assuming them. The anomalous-correlation estimate requires the fourth-root bound (5.15), and the two-point identification is made through the Hilbert--Schmidt Weyl difference quotient (5.21)--(5.22).

\section*{Declarations}
\noindent Funding and competing interests. None.\\
Author contributions. Lin Tao is the sole author.\\
Data availability. All proofs are included. The supplement checks the two-mode example only.\\
AI assistance. The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author personally checked and understood some, but not all, parts of the work.

\end{document}